\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\dsp}{\operatorname{dsupp}}
\newcommand{\assig}{\mathrel{\longrightarrow}}
\title{Undecidability of Exact Reachability in Unordered Data Petri Nets}
\author{Yuxuan Du}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that exact reachability in unordered data Petri nets is
undecidable. The result holds for a zero target and transition templates
whose entries belong to \(\{-1,0,1\}\) and whose data support has size at
most two. With support size at most one, reachability reduces to ordinary
vector addition system reachability and is decidable. The reduction uses
a three-place construction that forces a successful run to use a new
data value at each simulated step, even though transitions cannot test
global freshness. At the last repeated value, exact emptiness would
require more transfers than the available history tokens can certify.
Freshness on runs reaching the target makes it possible to simulate a
two-counter machine.
\end{abstract}

\section{Introduction}
Unordered data Petri nets extend ordinary Petri nets by attaching data
values to tokens. A transition can compare values occurring in one step
for equality or inequality, but cannot order them or test whether a
value has appeared earlier in a run. Exact reachability in this model
was listed as open in the work on coverability trees by Hofman
et al.~\cite{Hofman16}. More recent work established decidability of
bi-reachability~\cite{KaminskiLasota24} and of integer
reachability~\cite{GuttenbergKaminskiLasota26}. These results concern,
respectively, mutual reachability and a relaxation that allows negative
markings. They do not decide ordinary one-way reachability over
nonnegative markings.

We reduce two-counter machine halting to exact reachability. The
construction guesses a data value \(y\) distinct from the current
value \(x\), without checking whether \(y\) has occurred before. An
auxiliary counter of transfer obligations and a ledger of previously
used names rule out repeated values \emph{on any run reaching the
target}. When the reduction uses this property to move a simulated
counter from \(x\) to \(y\), any tokens left at \(x\) cannot be deleted
later. This is what makes an unchecked zero-branch guess sound.

\section{Model and statement}
Let \(D\) be a countably infinite set and \(P\) a finite set of places.
A marking is a finitely supported map \(M:D\times P\to\NN\), where
\(0\in\NN\). Write \(Q(x)\) for the unit vector at coordinate \((x,Q)\).
For a finitely supported vector \(v:D\times P\to\ZZ\) write
\[
\dsp(v)=\{x\in D:\ v(x,Q)\ne 0\text{ for some } Q\in P\}.
\]
Following the vector definition in \cite[Definition~2.1]{Hofman16},
an unordered data Petri net is a finite collection of such integer
vectors, called templates. A template \(v\) can fire at \(M\) with any
permutation \(\pi\) of \(D\) such that \(M+\pi v\) is nonnegative; the
result is \(M+\pi v\). Here \((\pi v)(x,Q)=v(\pi^{-1}(x),Q)\).
Exact reachability asks whether a given marking \(M_{\mathrm{in}}\)
can reach a given marking \(M_{\mathrm{out}}\).

Distinct names in the support of a template must be instantiated by
distinct values. Any injection on this finite set extends to a
permutation of \(D\). Thus a finite list of local equality types
can be expressed by finitely many templates, without distinguished
data constants. We use this fact below only for one- and two-name
templates, after eliminating a three-name action.

\begin{theorem}\label{thm:main}
Exact reachability in unordered data Petri nets is undecidable, even
when the target is the zero marking and every template \(v\) satisfies
\[
|\dsp(v)|\le 2,
\qquad
v(x,Q)\in\{-1,0,1\}\quad(x\in D,\ Q\in P).
\]
If instead every template has data support of size at most one, exact
reachability is decidable.
\end{theorem}

\section{A certificate for globally distinct names}\label{sec:fresh}
Use three places \(Y,R_0,R_1\), initially empty. The construction is
described first with finite control that can carry one or two names.
There are \(n\) ordinary rounds followed by one terminal round. The
current names are \(x_0,\ldots,x_n\), one for each round. The control
starts with parity \(p=0\) and flips \(p\) after each ordinary round.
Within a round the parity and the stored names are fixed.

In an ordinary round with current name \(x\), choose a name \(y\ne x\).
Repeat the following action any finite number of times, each time
choosing \(z\ne x\):
\begin{equation}\label{eq:transfer}
Y(x)+R_p(z) \assig Y(y)+R_{1-p}(z).
\end{equation}
Then commit by adding \(Y(y)+R_{1-p}(x)\), changing the current
name to \(y\), and flipping \(p\). In a terminal round at \(x\), repeat
\begin{equation}\label{eq:terminal}
Y(x)+R_p(z) \assig R_{1-p}(z),\qquad z\ne x.
\end{equation}
Afterwards, remove history tokens from \(R_0,R_1\) individually. There
are no further actions on \(Y\). A loop can be exited at any time; an
exit does not test emptiness. The actions just described are the only
actions on these three places.

\begin{lemma}\label{lem:fresh}
If such an execution finishes with \(Y\) empty, the current names
\(x_0,\ldots,x_n\) are pairwise distinct. In addition, each round
processes every \(Y\)-token present at its start. Conversely, any
pairwise distinct sequence \(x_0,\ldots,x_n\) can be realized by
an execution ending with all three places empty.
\end{lemma}

\begin{proof}
At the start of round \(i\), for \(0\le i\le n\), there are exactly
\(i\) tokens in \(Y\), with names drawn from
\(\{x_0,\ldots,x_i\}\). The multiset of history names across
\(R_0,R_1\) is exactly \([x_0,\ldots,x_{i-1}]\). Each ordinary
transfer preserves the total number of \(Y\)-tokens and the multiset
of history names; each commit adds one \(Y\)-token and records the
name of the completed round. These counts hold even if earlier loops
were exited before all transfers were done.

Suppose a name repeats, and choose the largest index \(i\) for which
\(x_i\) occurred at a smaller index. No name in
\(\{x_0,\ldots,x_i\}\) can be current after round \(i\).
A \(Y\)-token present at the start of that round can therefore never
be removed in a later round unless it is first processed in round
\(i\): later actions consume \(Y\)-tokens only at their current
names. Emptiness of \(Y\) at the end thus requires at least \(i\)
transfers in round \(i\). But at least one of the \(i\) history tokens
has name \(x_i\), so it cannot be used in that round. Each of the
others can be used at most once, since the parity is fixed and its
use moves it to the opposite place. There are at most \(i-1\)
transfers, a contradiction. This also applies if round \(i\) is
terminal.

Once the names are pairwise distinct, a \(Y\)-token not processed
during its round cannot be processed at any later current name.
For the converse, maintain that all \(Y\)-tokens are at the current
name at the start of a round and all history tokens are in \(R_p\).
None of the history tokens has the current name. Use each of them
once, then commit or, in the terminal round, clear the two history
places. This establishes the desired execution, including the case
\(n=0\).
\end{proof}

\section{Simulation of a two-counter machine}\label{sec:simulation}
We use the halting problem for the precise instruction model in
\cite[Definition~2, Problem~5, Theorem~6]{Dudenhefner22}.
An increment instruction increases one counter and advances to the
next instruction. A conditional decrement on counter \(j\) jumps
to the specified instruction and decrements if the counter is
positive; otherwise it advances without changing the counter.
An instruction index outside the program is halting. The program and
initial configuration are input to the reduction.

Add two places \(C_0,C_1\) to the three places of
Section~\ref{sec:fresh}. Initially all counter tokens carry a fixed
name \(x_0\) and their multiplicities are the two input counter
values. The finite control tracks the instruction index, the phase,
and the parity. It stores \(x\) at the start of a round and \(x,y\)
after guessing \(y\ne x\).

For an increment of counter \(j\), first add one token \(C_j(y)\).
For a conditional decrement, guess either the positive branch, which
first consumes one token \(C_j(x)\), or the zero branch, which does
not change the marking. The control records the corresponding
successor. Before executing the history loop
\eqref{eq:transfer}, allow arbitrarily many moves \(C_k(x)\assig
C_k(y)\) for each allowed \(k\). Both places are allowed for an
increment or a positive branch; only the other counter is allowed for
a zero branch. The history loop and commit then proceed with the same
pair \(x,y\) and parity. All commits go to the recorded successor.
A round cannot skip its commit.

Only a halting instruction index permits entering the terminal
round. At its current name \(x\), first allow deletion of \(C_0(x)\)
and \(C_1(x)\) tokens. No counter token with another name can be
deleted. Next execute \eqref{eq:terminal}, then allow individual
deletion of history tokens. There are no counter or \(Y\) actions
after this phase. The exit from this phase removes the final control
token without testing the data places. The required target is
\emph{exactly} zero, including the control places.

\begin{lemma}\label{lem:counter}
There is an execution of the controlled construction to the zero target
if and only if the two-counter machine halts on the input configuration.
\end{lemma}
\begin{proof}
Consider an execution to zero. Its projection on \(Y,R_0,R_1\)
satisfies Lemma~\ref{lem:fresh}; in particular, the round names are
pairwise distinct. If a counter token with the current name of an
ordinary round remains at the end of that round, it survives every
later action, including terminal counter deletion. This contradicts
the zero target. Therefore all residual counter tokens at the current
name are transported in every ordinary round. The positive branch
must have had a token to consume. The zero branch, which leaves
the tested place untransported, is possible on a successful run only
when that counter is actually zero. The destination name has never
been current, and no earlier round could have written counter tokens
with that name: all destinations of earlier rounds became their
immediate successor names. Thus the counts at the new name are exactly
the machine's successor counts. Induction on the rounds proves that
the successful execution follows a halting machine computation.

Conversely, take a halting computation and choose a distinct name for
each ordinary round and its terminal successor. Perform the branch
actions dictated by the computation, transport all residual counter
tokens, and follow the successful history execution from
Lemma~\ref{lem:fresh}. At the terminal round all counter tokens are
at the current name and may be deleted. The exit reaches zero.
\end{proof}

\section{Compilation with two names per template}\label{sec:compile}
We implement the finite control in the net itself. For each control
location \(q\) use its own control place \(A_q\), and, if it stores two
names, a second control place \(B_q\). A one-name control
configuration is encoded by \(A_q(x)\); a two-name one by
\(A_q(x)+B_q(y)\) with \(x\ne y\).
Duplicate each location with an extra bit and require every
complete control edge to flip that bit. This bit is independent of the
history parity. In particular, even a logical self-loop changes the
control places. This prevents the negative and positive control
coordinates of an edge from cancelling in a net-effect template.

For an edge with source control multiset \(C\), target control
multiset \(C'\), and data update \(u\), use the vector
\(-C+C'+u\). The names shared across these expressions are the same
names in a template. For example, the commit from \(q\) to \(q'\)
in an ordinary round is
\[
-A_q(x)-B_q(y)+A_{q'}(y)+Y(y)+R_{1-p}(x),\qquad x\ne y.
\]
The initial guess is a separate edge from a one-name to a two-name
location. Counter transfers use just the names in the appropriate
control state. At terminal history deletion the deleted name may
or may not match the one stored in the control; include one
template for each equality type. The terminal transfer
\eqref{eq:terminal} uses the current name and a distinct history
name. All these templates use at most two names.

The only three-name action is \eqref{eq:transfer}. For each copy of
its control edge \(q\to q'\), take three fresh control places
\(I,J,K\) and replace the edge by
\begin{align*}
 &-A_q(x)-B_q(y)-Y(x)+I(x)+J(y)+Y(y),
 &&x\ne y,\\
 &-I(x)-R_p(z)+K(x)+R_{1-p}(z),
 &&x\ne z,\\
 &-K(x)-J(y)+A_{q'}(x)+B_{q'}(y),
 &&x\ne y .
\end{align*}
The first step fixes both stored names and performs the \(Y\)-move.
The second step uses a history name distinct from \(x\). It leaves
\(J(y)\) unchanged, so \(z=y\) is allowed exactly as in the
original rule. The third step restores the normal two-name control.
At either intermediate stage the only enabled control edge is the
corresponding next step, if its data requirements are met.
The history requirement of the second step is unaffected by the first.
A path completing all three steps has exactly the effect of
\eqref{eq:transfer}; a path stuck midway cannot reach zero because
it still contains its intermediate control tokens.
All negative and positive terms within each template are on
different coordinates, and each coordinate is changed by at most one.

Initialize the control with the single token for the initial
location and its name. Every edge requires the full normal or
intermediate control multiset it purports to consume. Induction
therefore gives exactly one valid control multiset at every stage
until exit. The exit requires the final one-name control token;
it consumes it without producing any token. After exit no template
can fire. Thus every path to zero in the net corresponds to an
execution of the controlled construction to zero. Conversely, each
controlled execution to zero compiles to a path to zero by expanding
each use of \eqref{eq:transfer} into the three displayed steps.
The compiled templates have coefficients in \(\{-1,0,1\}\) and
data support of size at most two. Together with
Lemma~\ref{lem:counter} and the cited halting theorem, this proves
the undecidability assertion of Theorem~\ref{thm:main}.

\section{The one-name case}
If each template has data support of size at most one, every
nonzero firing changes only the vector of place counts at a single
name. Its legality depends only on that vector. At each name the
available local updates are the same finite list of integer vectors,
obtained by forgetting the name in each nonzero template. Ignore
zero templates. For each name in the finite union of the supports of
the input and target markings, solve the ordinary VAS reachability
instance for the corresponding local vectors~\cite{Leroux10}.
A global path projects to such a path at every name. Conversely, the
finitely many computed local paths may be performed one at a time,
never changing other names. This proves the decidable side of
Theorem~\ref{thm:main}.

\section{Scope of the reduction}
The reduction uses no primitive for generation of genuinely fresh
names. The selected destination can be an old name, but successful
paths are forced not to use it. This distinguishes the construction
from the fresh-name nets studied in \cite{RosaFrutos11}. Moreover,
the argument does not transfer to integer semantics: a negative
intermediate coordinate would invalidate the bound on how many
history tokens a round can use. Requiring a cover rather than exact
equality also loses the argument, since an abandoned token would no
longer block acceptance. Finally, the exit consumes the only
control token and leaves no enabled transition. The construction
therefore imposes no return path from the zero target.

\end{document}